\documentclass[11pt,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Block homogeneity of Schlumprecht's space}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\an}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\iso}{\simeq}
\DeclareMathOperator{\supp}{supp}
\allowdisplaybreaks[1]

\title{Block homogeneity of Schlumprecht's space}
\date{December 20, 2026}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}

\begin{document}
\begin{abstract}
We show that every infinite-dimensional block subspace of the canonical
basis of Schlumprecht's space $S$ is isomorphic to $S$, with a uniform
bound on the isomorphism constants. This gives a negative answer to a
question of Ferenczi and Rosendal. The main step is to replace a given
block sequence by an equivalent block sequence spanning a complemented
subspace. The replacement uses normalized constant vectors of several
lengths, arranged according to the sums of the norms of successive
restrictions of each original block.
\end{abstract}
\maketitle

\section{Introduction}

We write $[x_i]$ for the closed linear span of a sequence $(x_i)$.
A block sequence of a basis consists of nonzero finite linear
combinations of the basis vectors with successive supports, that is,
$\max\supp x_i<\min\supp x_{i+1}$ for every $i$.
A basis $(e_i)$ of a Banach space $X$ is \emph{block homogeneous} if
$[x_i]\iso X$ for every infinite normalized block sequence $(x_i)$
of $(e_i)$. Ferenczi \cite[Question 5.2]{F} and Ferenczi and Rosendal
\cite[Question 34]{FR} asked whether a space with an unconditional
block homogeneous basis must be isomorphic to $c_0$ or to $\ell_p$
for some $1\le p<\infty$.

Let $S$ be the space constructed by Schlumprecht \cite{S}, with
canonical basis $(e_i)$. The case of constant coefficient blocks
was pointed out in \cite[p.~850]{F}, following Kutzarova and Lin
\cite{KL}. We consider arbitrary coefficients.

\begin{theorem}\label{main}
There is a constant $C$ such that for every normalized block
sequence $(x_i)_{i=1}^{\infty}$ of $(e_i)$ in $S$ there is an
isomorphism $T:S\to [x_i]$ onto $[x_i]$ with
$\norm{T}\norm{T^{-1}}\le C$.
\end{theorem}

The basis of $S$ is $1$-unconditional and $1$-subsymmetric. We recall
below why $S$ is isomorphic to none of the spaces in the question. Zippin's theorem (see \cite{FR}) asserts that a normalized Schauder
basis which is equivalent to each of its normalized block bases
must be equivalent to the canonical basis of $c_0$ or $\ell_p$ for $1\le p<\infty$.
The corresponding statement for isomorphism of their closed linear
spans fails by Theorem~\ref{main}. Indeed, by
\cite[Lemma 4]{S}, the normalized constant vectors
\[
 u_i=\frac{\log_2(n+1)}{n}\sum_{j\in E_i}e_j,
 \qquad 1\le i\le n,
\]
on successive intervals $E_i$ of length $n$ satisfy
\[
 \left\|\sum_{i=1}^{n}u_i\right\|
 =\frac{n\log_2(n+1)}{\log_2(n^2+1)}
 \ge \frac{n}{2}.
\]
Concatenating such finite block sequences for increasing $n$ gives
a normalized block basis inequivalent to $(e_i)$, since
$\|\sum_{i=1}^{n}e_i\|=n/\log_2(n+1)$ and $(e_i)$ is subsymmetric.
Its closed linear span is nevertheless isomorphic to $S$
by Theorem~\ref{main}.

We first compare two block sequences by cutting their vectors into
intervals. The comparison only requires finitely many inequalities at
each step, provided that their number is chosen after the preceding
blocks. The equivalent norm of Androulakis and Schlumprecht
\cite[Lemma 3.3]{AS} allows us to make this comparison without
multiplying constants along a norming tree.

For a unit vector $x\in c_{00}$ and an integer $L$ we then construct
a positive vector $z$ and a functional $w$ supported on the same
interval, with $w(z)=1$. If $\sigma_t(x)$ is the largest sum of the
norms of $t$ successive restrictions of $x$, the two estimates are
\[
  \sigma_t(z)\le 9\sigma_t(x)\quad(1\le t\le L),
  \qquad
  |w(b)|\sigma_t(x)\le 8\sigma_t(b)\quad(t\ge1).
\]
The first estimate bounds the map taking the given blocks to the
new ones. The second bounds its left inverse on all of $S$.
We finish by a decomposition argument.

\section{Comparison of block sequences}

All the arguments work over the real or complex field. Write
$f(s)=\log_2(1+s)$ for $s\ge 1$. For a finite interval $E$ in $\N$,
$Ex$ denotes the coordinate restriction of $x$ to $E$. We put
\[
 \sigma_t(x)=\sup_{E_1<\cdots<E_t}
                  \sum_{j=1}^t\norm{E_jx},\qquad t\in\N.
\]
We allow fewer than $t$ intervals, equivalently one may pad by zero
terms. The norm on $S$ is given on $c_{00}$ by
\begin{equation}\label{implicit}
 \norm{x}=\max\left\{\norm{x}_\infty,\
                \sup_{r\ge2}\frac{\sigma_r(x)}{f(r)}\right\}.
\end{equation}
In particular $\sigma_1(x)=\norm{x}$. By unconditionality, in
evaluating \eqref{implicit} on a nonzero vector one can use
partitions of the interval from its first to its last nonzero
coordinate. Empty contributions can be dropped. A split with just
one nonzero part cannot norm the vector. Thus if the supremum norm
does not suffice, the norm is attained by a partition into $r\ge2$
nonzero parts.

We use the equivalent norm $\an{\cdot}$ of \cite[Lemma 3.3]{AS}.
Its implicit formula is \eqref{implicit} with splits of length
$l\ge3$, denominator $\log_2(1+l/2)$ and the same new norm on the
pieces. For some absolute $C_0$ we have
$\norm{x}\le\an{x}\le C_0\norm{x}$. Moreover,
\begin{equation}\label{double}
 \sum_{j=1}^s\an{E_j x}\le f(r)\an{x}
 \quad(r\ge2,\ s\le 2r,\ E_1<\cdots<E_s).
\end{equation}
Indeed, take $l=2r$ and add intervals beyond the support of $x$
if needed. Both norms are lattice norms,
so the real estimates apply also to complex scalars by taking
coordinatewise moduli. Set
\[
 B(x)=\sup_{E<F}\big(\an{Ex}+\an{Fx}\big).
\]
We allow an empty interval here. Then
$\an{x}\le B(x)\le 2\an{x}$.

\begin{lemma}\label{compare}
Let $(y_i)$ be normalized successive blocks and let $(z_i)$ be
successive blocks in $S$. Let $K\ge1$. Suppose that $L_i$ are
positive integers such that
\begin{equation}\label{comparehyp}
 \sum_{j<i}\norm{z_j}_1\le f(L_i),\qquad
 \sigma_t(z_i)\le K\sigma_t(y_i)\quad(1\le t\le L_i).
\end{equation}
Here $\norm{\cdot}_1$ is the sum of the absolute values of the
coordinates in the canonical basis. For every finitely supported
scalar sequence $(a_i)$, writing $y=\sum_i a_i y_i$, we have
\begin{equation}\label{compareconcl}
 \left\|\sum_i a_i z_i\right\|
 \le 2K\an{y}+(K+1)B(y).
\end{equation}
If $\sigma_t(z_i)\le K\sigma_t(y_i)$ for all $t\ge1$, the first
condition in \eqref{comparehyp} can be omitted and the bound is
$2K\an{y}$.
\end{lemma}

\begin{proof}
We prove both assertions by induction on the number of terms.
Zero coefficients and zero $z_i$ may be discarded, by
unconditionality on the right. The estimate for the supremum norm,
including the case of one term, follows from $\norm{z_i}\le K$ and
$\max_i|a_i|\le\norm{y}$.

Choose a norming partition $E_1<\cdots<E_r$ for $\sum_i a_i z_i$
as in \eqref{implicit}. In the first assertion let $p$ be the last
index in the sum with $L_p<r$. Take as initial part all the indices
up to and including $p$. If there is no such $p$, or in the second
assertion, take the initial part to be empty. Write $y^-$ and $y^+$
for the corresponding initial and remaining sums of the $a_i y_i$.
The contribution of a nonempty initial part is at most
\[
 \max_{j\le p}|a_j|
 \left(\frac{\sum_{j<p}\norm{z_j}_1}{f(r)}
             +\frac{\sigma_r(z_p)}{f(r)}\right)
 \le (K+1)\an{y^-}.
\]

Among the remaining indices, let $I$ consist of those for which
$z_i$ meets $t_i\ge2$ parts of the partition. Each such block
uses $t_i-1$ distinct boundaries, and no boundary is used twice.
Thus $\sum_{i\in I}(t_i-1)\le r-1$. Put
$h_i=\lceil t_i/2\rceil\le t_i-1$.
The contribution of $i\in I$ before division by $f(r)$ is bounded by
\[
 |a_i|\sigma_{t_i}(z_i)
 \le K\sigma_{t_i}(a_i y_i)
 \le 2K\sigma_{h_i}(a_i y_i).
\]
For $1\le j\le r$ let $H_j$ comprise the remaining blocks wholly
contained in $E_j$, and put $Y_j=\sum_{i\in H_j}a_i y_i$.
Each nonempty $H_j$ consists of consecutive indices in the reduced
list and has fewer indices than the original sum.
The induction hypothesis applies to each of these groups.

The $Y_j$ and the blocks $a_i y_i$ for $i\in I$ occur in their
original order, with disjoint ranges. Choosing the $h_i$ restrictions
inside the range of $y_i$ uses, together with the nonempty $Y_j$,
at most $r+\sum_{i\in I}h_i\le 2r$ intervals. By \eqref{double},
\[
 \sum_j\an{Y_j}+\sum_{i\in I}\sigma_{h_i}(a_i y_i)
 \le f(r)\an{y^+}.
\]
This proves the second assertion. For the other term in the induction
hypothesis apply \eqref{double} separately to the at most two
intervals defining $B(Y_j)$ for each $j$. This gives
\[
 \an{y^-}+\frac1{f(r)}\sum_j B(Y_j)
 \le \an{y^-}+\an{y^+}\le B(y).
\]
Combining the two estimates gives \eqref{compareconcl}.
\end{proof}

\section{A finite construction}

The idea is to use many lengths of constant vectors. At a given
large split only one length will require a sharp estimate. We arrange
the vectors so that the mass of this length in any interval
is controlled by a concave function. The same arrangement controls
how many different lengths occur in each part of a dyadic partition,
which gives the estimate for the functional.

Fix a finitely supported unit vector $x$ and write
$P(n)=\sigma_n(x)$ for $n\ge1$. Then $P(1)=1$,
$P(n)\le f(n)$ and $P(n)=\norm{x}_1$ for $n\ge|\supp x|$.
For positive integers $a,b,n$ we have
\begin{equation}\label{groups}
 P(n)\le f(a)P(\lceil n/a\rceil),\qquad
 P(n)\le \lceil n/b\rceil P(b).
\end{equation}
For the first inequality group the intervals in successive groups
of at most $a$, and use \eqref{implicit} on the interval spanned by
each group. The second follows by summing over groups of at most $b$.

\begin{lemma}\label{majorant}
There is a nondecreasing concave function $F$ on $[0,1]$ with
$F(0)=0$ such that
\begin{align}
  P(n)&\le nF(1/n)\le 2P(n) \qquad(n\in\N), \label{samples}\\
  \sum_{j=1}^r F(t_j)&\le f(r)F\left(\sum_{j=1}^r t_j\right)
  \quad\left(t_j\ge0,\ \sum_{j=1}^r t_j\le1\right).
  \label{splitF}
\end{align}
\end{lemma}

\begin{proof}
For $s>0$ put
\[
 Q(s)=\sup\left\{
 \sum_j\lambda_j\frac{P(n_j)}{f(a_j)}:
 \ \sum_j\lambda_j=1,\quad
 \sum_j\lambda_j\frac{n_j}{a_j}\le s\right\},
\]
where the lists are finite, $\lambda_j\ge0$ and $a_j,n_j\in\N$.
This function is bounded by $\norm{x}_1$, nondecreasing and concave
by mixing lists. Taking $a_1=1$, $n_1=n$ gives $P(n)\le Q(n)$.
By \eqref{groups},
\[
 \frac{P(k)}{f(a)}
 \le P(\lceil k/a\rceil)
 \le \left\lceil\frac{k}{an}\right\rceil P(n)
 \le \left(1+\frac{k}{an}\right)P(n).
\]
It follows that $Q(n)\le 2P(n)$.

For $r\in\N$ we have $Q(rs)\le f(r)Q(s)$. Indeed replace
each $a_j$ by $ra_j$ and use $f(ra)\le f(r)f(a)$ for $r,a\ge1$.
For completeness, the derivative in $a$ of
$f(r)f(a)-f(ra)$ is nonnegative for $a\ge1$, since
$f(r)\ge 2r/(1+r)$, and the difference vanishes at $a=1$.

Let $F(t)=tQ(1/t)$ for $0<t\le1$ and $F(0)=0$.
Concavity follows from that of $Q$ by using weights proportional to
the $t$-coordinates in a convex combination. The function is
nondecreasing since $Q(s)/s$ is nonincreasing, and is continuous
at zero by boundedness of $Q$. This proves \eqref{samples}.
For $t=\sum_jt_j>0$, Jensen's inequality gives
\[
 \sum_jF(t_j)\le r F(t/r)=tQ(r/t)\le f(r)F(t).
 \qedhere
\]
\end{proof}

\begin{proposition}\label{local}
For every finitely supported unit vector $x$ of $S$ and every
$L\in\N$ there are a positive vector $z$ and a positive functional
$w$ with the same finite interval as support such that $w(z)=1$,
\begin{align}
  \sigma_t(z)&\le 9P(t) &&(1\le t\le L), \label{zupper}\\
  |w(b)|P(t)&\le 8\sigma_t(b) &&(t\in\N,\ b\in S). \label{wbound}
\end{align}
The interval may start arbitrarily far out in the basis.
\end{proposition}

\begin{proof}
Choose $N=2^D\ge|\supp x|$ with $D\ge1$. For $0\le l\le D$ set
\[
 W_l=2^{\lfloor\log_2 P(2^l)\rfloor},\qquad W=W_D.
\]
We have $W_0=1$, and $W_l/W_{l-1}$ is either $1$ or $2$ by
\eqref{groups}. Mark the positions $l$ for which this ratio is $2$.

List the $N$ binary words $\nu$ of length $D$ in lexicographic
order. Give two words the same label if and only if they agree at
all marked positions. Number the labels $1,\ldots,W$ and write
$j(\nu)$ for the label of $\nu$. A cell of level $l$ consists of
the consecutive words with a given initial segment of length $l$.
It contains exactly $W/W_l$ labels, each occurring
\begin{equation}\label{number}
       \frac{N}{2^l}\frac{W_l}{W}
\end{equation}
times. In particular every label occurs $N/W$ times in the full list.

\medskip
\noindent\emph{Choice of lengths.}
On an interval of length $m$ let $u_m$ denote the constant vector
with nonzero coefficient $f(m)/m$. We use Schlumprecht's formula
$\norm{\sum_{i=1}^m e_i}=m/f(m)$ \cite[Lemma 4]{S}.
Thus $\norm{u_m}=1$ and, for every $\eta>0$, all sufficiently
large $m$ satisfy
\begin{equation}\label{flat}
 \norm{E u_m}\le \frac{|E\cap\supp u_m|}{m}+\eta
 \quad\text{for all intervals }E.
\end{equation}
Indeed, for $1\le k\le m$ the norm of the restriction to $k$
coordinates is $(k/m)f(m)/f(k)$. Given $0<c<1$, the ratio
$f(m)/f(k)$ tends uniformly to $1$ for $k\ge cm$. For $k<cm$
use the bound at $\lceil cm\rceil$ and then let $c$ decrease to zero.
It follows also that for fixed $R$, $\sigma_R(u_m)\le2$ for all
sufficiently large $m$, by applying \eqref{flat} with error $1/R$.

Put $\varepsilon=1/(100L(N+1))$. Choose an integer $R_1\ge2$ with
$f(R_1)\ge 2W/\varepsilon$, and take
$0<\eta\le\varepsilon/(100WR_1)$. Once $R_j$ has been fixed,
choose $m_j$, and then $R_{j+1}$ if $j<W$. Take both sequences
strictly increasing and require
\begin{equation}\label{scale}
 \begin{gathered}
  m_j\ge N,\qquad u_{m_j}\text{ satisfies \eqref{flat}},\qquad
             \sigma_{R_j}(u_{m_j})\le2,\\
  f(R_{j+1})\ge W f(m_j)/\varepsilon\qquad (j<W).
 \end{gathered}
\end{equation}
Set $R_{W+1}=\infty$.

\medskip
\noindent\emph{The vector and the functional.}
Replace each word $\nu$ by a consecutive interval $I_\nu$ of
length $m_{j(\nu)}$, in the order of the words, without gaps.
Let $u_\nu$ be the copy of $u_{m_{j(\nu)}}$ on $I_\nu$, and put
$B_j=\bigcup_{j(\nu)=j}I_\nu$. Define
\begin{equation}\label{zw}
 z=\frac{W}{N}\sum_\nu u_\nu,\qquad
 w=\frac1W\sum_{j=1}^W w_j,\qquad
 w_j=\frac1{f(m_j)}\sum_{k\in B_j}e_k^* .
\end{equation}
Each $w_j(z)=1$. By \eqref{implicit} applied to singletons,
\[
 \norm{w_j}\le\frac{f(m_jN/W)}{f(m_j)}\le2,
\]
where the last inequality uses $m_j\ge N$. If $A$ is the interval
of coordinates belonging to a cell of level $l$, then
\[
 \norm{w|_A}\le \frac{2}{W_l}\le\frac{4}{P(2^l)}
\]
by the count of labels in the cell. Given $t\ge1$, take
$l=\min\{D,\lfloor\log_2 t\rfloor\}$. Then $2^l\le t$ and
$P(t)\le 2P(2^l)$, using the constancy of $P$ beyond $N$.
Summing the preceding estimate over the $2^l$ cells gives
\eqref{wbound}.

\medskip
\noindent\emph{Estimate on an interval.}
Give each coordinate in $I_\nu$ mass $1/(N|I_\nu|)$ and write
$\mu$ for the resulting probability measure. Thus every word has
mass $1/N$. Let $F$ be as in Lemma~\ref{majorant}. For any interval
$E$ put $t=\mu(E)$. For every label $j$,
\begin{equation}\label{density}
 W\mu(E\cap B_j)\le 4F(t).
\end{equation}
For $0<t<1/N$ this follows from $Q(1/t)\ge P(N)\ge W$.
Otherwise, if $t\ge1/N$, choose $l$ with
$t\le 2^{-l}<2t$. The interval meets at most two level $l$ cells
in positive mass. In each of them the mass of label $j$, multiplied
by $W$, is at most $2^{-l}W_l$ by \eqref{number}. Hence the left
side is bounded by $4tP(2^l)\le 4tQ(1/t)$. The case $t=0$ is
immediate.

We claim that
\begin{equation}\label{interval}
                 \norm{Ez}\le 4F(\mu(E))+1/L.
\end{equation}
We may restrict $E$ to the support of $z$. If $E$ is contained in
one $I_\nu$, \eqref{flat} gives
\begin{equation}\label{single}
 \norm{Ez}\le Wt+\eta W/N\le F(t)+\eta W/N.
\end{equation}
Here $t\le1/N$. If the norm is attained at a single coordinate,
one can apply \eqref{single} to that coordinate.

Next consider a partition of $E$ into $r\ge R_1$ successive
intervals $E_h$. Choose $j$ with $R_j\le r<R_{j+1}$.
We estimate $f(r)^{-1}\sum_h\norm{E_h z}$ by separating the labels.
For $j>1$, the labels below $j$ contribute at most
\[
 \frac1{f(r)}\sum_{k<j}\norm{B_k z}_1
 =\frac{\sum_{k<j}f(m_k)}{f(r)}
 \le\frac{W f(m_{j-1})}{f(R_j)}\le\varepsilon .
\]
This sum is empty for $j=1$. If $j(\nu)>j$, then
$r<R_{j+1}\le R_{j(\nu)}$ and $\sigma_r(u_\nu)\le2$ by
\eqref{scale}. All such words together contribute at most
$2W/f(r)\le\varepsilon$. For label $j$ alone we have
\[
 \frac1{f(r)}\sum_h\norm{E_h B_j z}
 \le \norm{E B_j z}
 \le \frac{W}{N}\sum_{j(\nu)=j}\norm{E u_\nu}
 \le W\mu(E\cap B_j)+\eta.
\]
Here and below a set acting on a vector denotes coordinate
restriction. By \eqref{density} this gives
\begin{equation}\label{large}
 \frac1{f(r)}\sum_h\norm{E_h z}
       \le 4F(t)+2\varepsilon+\eta .
\end{equation}

It remains to account for repeated splits of length less than $R_1$.
Starting with $E$, stop on intervals contained in one $I_\nu$.
Also stop if a coordinate norms the restriction or if a norming
partition has at least $R_1$ parts. In the coordinate case use
the estimate for the singleton and monotonicity of $F$.
At every other node pass to a norming partition with
$2\le r<R_1$ nonzero parts, giving each child the weight of the
parent divided by $f(r)$. The root has weight $1$.
The resulting tree is finite since the supports strictly decrease.
By \eqref{splitF} the total of the weighted main terms
$4F(\mu(A))$ at terminal intervals $A$ is at most $4F(t)$.

Here are the error bounds. A terminal interval where \eqref{large}
is used crosses a boundary between two consecutive $I_\nu$. These
terminals are disjoint, so there are at most $N-1$ of them. Every
nonterminal interval also crosses such a boundary. At each depth
there are at most $N-1$ nonterminal intervals, each with fewer than
$R_1$ children. The sum of the weights of all terminals is at most
\[
 1+NR_1\sum_{d=1}^{\infty} f(2)^{-d}\le4NR_1 .
\]
Consequently the weighted error from \eqref{large} and \eqref{single}
together is at most
\[
 (N-1)(2\varepsilon+\eta)+4WR_1\eta\le 1/L .
\]
This proves \eqref{interval}.

Finally, if $1\le t\le L$ and $E_1<\cdots<E_t$, concavity and
monotonicity of $F$ give
\[
 \sum_{h=1}^t\norm{E_h z}
 \le 4tF(1/t)+t/L
 \le 8P(t)+1\le9P(t).
\]
This proves \eqref{zupper}. Translating the construction preserves
all the estimates by subsymmetry.
\end{proof}

\section{Complemented copies and decomposition}

We take finite direct sums with the maximum norm. We say that
a family of isomorphisms is uniform if the products of the norms
of the maps and their inverses are bounded by a common constant.
A complemented embedding of $U$ into $V$ will be specified by
operators $A:U\to V$ and $B:V\to U$ with $BA=I_U$.

\begin{proposition}\label{forward}
Let $X=[x_i]$ be a normalized block subspace of $S$. There are
operators $A:X\to S$ and $B:S\to X$ with $BA=I_X$ and both norms
bounded by absolute constants. Moreover $(Ax_i)$ is a block
sequence of the canonical basis of $S$.
\end{proposition}

\begin{proof}
Having chosen $z_1,\ldots,z_{i-1}$, take $L_i$ large enough that
$\sum_{j<i}\norm{z_j}_1\le f(L_i)$. Apply Proposition~\ref{local}
to $x_i$ and $L_i$ to obtain $z_i,w_i$ on an interval $J_i$ after
the preceding intervals. Define
\[
 Ax_i=z_i,\qquad Bb=\sum_i w_i(b)x_i\quad (b\in c_{00}).
\]
The first assertion of Lemma~\ref{compare}, with $K=9$, gives
$\norm{A}\le 38C_0$.

For the other direction put $b_i=J_i b$, omitting zero terms.
For every $t\in\N$, \eqref{wbound} gives
\[
 \sigma_t\left(\frac{w_i(b)}{\norm{b_i}}x_i\right)
     \le 8\sigma_t\left(\frac{b_i}{\norm{b_i}}\right).
\]
Apply the last assertion of Lemma~\ref{compare} with coefficients
$\norm{b_i}$. It follows that
\[
  \norm{Bb}\le16\an{\sum_i b_i}\le16C_0\norm{b}.
\]
Thus both operators extend by continuity. Since $w_i(z_j)$ is the
Kronecker delta, $BA=I_X$, and $AB$ projects $S$ onto $[z_i]$.
\end{proof}

For the converse we include the uniform form of the complemented
copy argument of Androulakis and Schlumprecht
\cite[Theorem 2.1]{AS}.

\begin{lemma}\label{back}
Every infinite-dimensional block subspace $X$ of $S$ contains a
complemented copy of $S$ with uniform bounds on the embedding and
its left inverse.
\end{lemma}

\begin{proof}
For any $n\ge2$ and in any tail of the block sequence spanning
$X$, there are successive normalized blocks $v_1,\ldots,v_n$
of that sequence with $\norm{\sum_j v_j}\ge n/2$. Indeed, if
all such sums had norm less than $n/2$, we could successively
group $n^k$ normalized blocks in groups of $n$, at each stage
normalizing the group sums. Unconditionality then gives an upper
bound $(n/2)^k$ for the original sum. By \eqref{implicit} its
norm is at least $n^k/f(n^k)$, a contradiction for large $k$.

For $u=\sum_{j=1}^n v_j/\norm{\sum_{j=1}^n v_j}$ we have
\[
 \sigma_t(u)\le \frac{2(n+2t)}n .
\]
In fact, among $t$ successive intervals each whole block contributes
at most once, and each interval partially meets at most two further
blocks. Choose successive such vectors $u_i$ in $X$, taking
$f(L_i)\ge\sum_{j<i}\norm{u_j}_1$ and then $n_i\ge4L_i$.
The map $e_i\mapsto u_i$ is uniformly bounded by
Lemma~\ref{compare}, since $\sigma_t(u_i)\le3$ for $t\le L_i$.

On each range $J_i$ of $u_i$ take a norm-one functional $u_i^*$
supported there and norming $u_i$. For every $t\ge1$,
$\sigma_t(u_i^*(b)e_i)\le\norm{J_i b}\le\sigma_t(J_i b)$.
The second part of Lemma~\ref{compare}, after normalizing the
nonzero $J_i b$ as above, gives a bounded map
$b\mapsto\sum_i u_i^*(b)e_i$ of norm at most $2C_0$. Its
restriction to $X$ is the required left inverse.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $X=[x_i]$. We first show that $S\iso X\oplus S$.
Following the repetition argument in \cite[Proposition 8]{KL},
form a sequence of successive copies of the $x_i$, one copy of
$x_i$ for each pair $(i,j)\in\N^2$, ordered first by $i+j$ and
then by $i$. Denote its span by $V$. A copy keeps the nonzero
coefficients in their original order. The terms with $j=1$ span
an isometric copy of $X$. The other terms span an isometric copy
of $V$, since $(i,j)\mapsto(i,j+1)$ preserves the order and the
coefficient lists. Here we use $1$-subsymmetry of the canonical
basis. The two coordinate projections have norm at most one, so
$V\iso X\oplus V$ with distortion at most two.

By Proposition~\ref{forward}, $S\iso V\oplus W$ for a space $W$.
This decomposition has uniform bounds. Indeed for any pair
$BA=I$ as above one can take $W=\ker B$ and use the maps
\[
 b\longmapsto (Bb,b-ABb),\qquad (v,w)\longmapsto Av+w .
\]
Consequently
\[
 S\iso V\oplus W\iso X\oplus V\oplus W\iso X\oplus S .
\]
By Lemma~\ref{back} we have $X\iso S\oplus G$ for some $G$, again
uniformly. The odd and even unit vectors give $S\iso S\oplus S$.
Hence
\[
 S\iso X\oplus S\iso G\oplus S\oplus S\iso G\oplus S\iso X.
\]
Only a fixed number of uniformly bounded decompositions was used.
\end{proof}

\begin{corollary}\label{negative}
There is a Banach space with an unconditional block homogeneous
basis which is isomorphic to none of the spaces $c_0$ and $\ell_p$,
$1\le p<\infty$.
\end{corollary}

\begin{proof}
By Theorem~\ref{main} it suffices to recall why $S$ cannot be
isomorphic to a space $Z$ on this list. Suppose that $T:S\to Z$
is an isomorphism, scaled so that $\norm{T^{-1}}=1$.
By a diagonal selection choose $(n_j)$ so that
$(Te_{n_j})$ converges coordinatewise. Put
$d_j=e_{n_{2j}}-e_{n_{2j-1}}$. The sequence $(Td_j)$ is
seminormalized and coordinatewise null. Thus we can choose a
subsequence $(d_{j_k})$ and successive blocks $b_k$ in $Z$ with
$\norm{Td_{j_k}-b_k}<2^{-k}$. Indeed, first choose $j_k$ to
make the restriction up to the preceding cut smaller than
$2^{-k-1}$, then choose the next cut to make the tail smaller
than $2^{-k-1}$.

The sums of the first $n$ vectors $b_k$ are bounded in $c_0$ and
have norm comparable to $n^{1/p}$ in $\ell_p$. The total error
is bounded by one, whereas unconditionality and \cite[Lemma 4]{S}
give
\[
 \left\|\sum_{k=1}^n d_{j_k}\right\|=\frac{2n}{f(2n)}.
\]
This quantity tends to infinity. Its ratio to $n^{1/p}$ tends
to zero for $p=1$ and to infinity for $p>1$, a contradiction.
\end{proof}

\begin{remark}
The projection in Proposition~\ref{forward} acts on the newly
constructed copy. No projection onto the initially prescribed
block subspace is needed.
\end{remark}

In the terminology of \cite[Question 31]{FR}, the isomorphism
relation on the block subspaces of $S$ has just one equivalence
class. This conclusion is restricted to block subspaces of the
canonical basis.

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author obtained the manuscript
only after an initial request to solve the problem and a series of
follow-up prompts. The author's role was limited to providing these
prompts. The author contributed no original mathematical work or text.

\end{document}